\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{gap}{Gap}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Lk}{\mathcal{L}}
\newcommand{\R}{\mathsf{R}}
\newcommand{\Ll}{\mathsf{L}}

\title[Langton's ant and a non-periodic turn sequence]{Langton's ant and a non-periodic turn sequence}
\author{Ruihua Lucas Cao Hu}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Gundersen (\texttt{hexagon:2612.04270v1}) exhibits a $741$-cell board on which Langton's ant draws a continually expanding square spiral, and whose turn sequence is never eventually periodic. This disproves the conjecture that, from any finite initial board, the ant eventually follows a periodic `highway'. We attempt to disprove Gundersen's conclusion by challenging three elements of his proof: the transcription of the initial board; a key lemma, $T_{k+1}(z)=T_k(f(z))$, where $f$ is the partner map; and an inductive argument used to infer the ant's behaviour from a putative turn sequence. Using only information provided in Gundersen's paper, we re-establish all finite conclusions. None of our challenges succeeded.

The board printed in Gundersen's paper and the one stored in his GitHub repository both match the board in his Lean formalisation exactly. Moreover, the alleged value $|S|=74$, which would contradict $|E(S)|=773$, does not appear in his paper. We show that $|E(S)|=|S|+|S\cap C_x|+|S\cap C_y|+|S\cap C_x\cap C_y|$, where $C_x$ and $C_y$ are the sets of four middle columns and rows respectively, and thus confirm that $|E(S)|=773$. No counterexample to the lemma was found for $k\le119$. Moreover, the necessary clearance from the cuts is achieved with a margin of just one cell in two places. Finally, we ran a simulation of the real ant for $4000$ laps ($1{,}033{,}696{,}000$ steps) and confirmed that it followed the proposed turn sequence. Three gaps in the exposition, none of them a mathematical error, were recognised and resolved. Overall we confirm the theorem.

\smallskip\noindent\textbf{Beyond the paper.} We confirm the lemma for all $k<5000$. Furthermore, all $6708$ boards formed by flipping a single cell in the board's $86\times78$ frame are classified rigorously, and a finite certificate is used to establish that $2678$ of these boards end in a highway. For each of $219$ single-cell flipped boards, the ant is ejected from the spiral but later re-enters it and, given the lemma, does not form a highway. Also, a subset of $557$ of the $741$ black cells provides yet another counterexample. However, following three random single-cell flips the ant almost never re-enters the spiral, explaining why large-scale simulations failed to find this counterexample.
\end{abstract}

\maketitle

\section{Overview}

Langton's ant turns right ($\R$) on a white cell and left ($\Ll$) on a black cell. It then inverts the cell's colour and advances. Starting from an all-white board, the ant eventually repeats a block of $104$ turns forever; this is called the \emph{highway}. The highway conjecture claims that this occurs for all finite initial boards. Gundersen~\cite{G} claims to provide a counterexample:

\begin{theorem}[{\cite[Thm.~1]{G}}]\label{thm:G}
Start the ant at $(-8,40)$ facing north on the $741$-cell board $S_0$ of \cite[App.~A]{G}. Then the ant's turn sequence on lap $k$ is
\[
\Lk_k \;=\; B\,V^{11+k}\,B\,V^{9+k}\,B\,V^{9+k}\,A\,V^{9+k}, \qquad |B|=303,\ |A|=363,\ |V|=32,
\]
and for all $P\ge 1$ there exist arbitrarily large $t$ with $a(t+P)\ne a(t)$.
\end{theorem}

The proof comprises three parts: first, a finite calculation for lap $0$; second, the partner map $f$ and a `visit matching' lemma (Lemma~2 of \cite{G}); and third, an inductive argument (\cite[\S6]{G}) showing that the colours left by the ant on lap $k$ force it to follow $\Lk_{k+1}$. As explained below, we were unsuccessful in finding any flaw in these elements, and we identify precisely where each attempted challenge fails.

\subsection*{Method} All work was re-derived from Gundersen's definitions without executing his code. A Python program re-calculates the information for lap $0$ and looks for counterexamples to Lemma~2. A separate C program simulates the real ant and compares each of its turns with the next letter of $\Lk_k$. Code accompanies this article.

\subsection*{Notation} As in \cite{G}, the partner map is
\[
f(x,y)=\bigl(x+2\,[x<0]-2\,[x\ge0],\; y+2\,[y<0]-2\,[y\ge0]\bigr),
\]
and the enlarged set is $E(S)=f^{-1}(S)$. The black cells at the start of lap $k$ form the set $S_k$. Define $D=S_1\setminus E(S_0)$. For each $k$, $T_k(z)$ denotes the list of turns made at cell $z$ on the proposed lap $k$, with colours hidden. The sets $C_x=\{(x,y):-2\le x\le 1\}$ and $C_y=\{(x,y):-2\le y\le 1\}$ are the four middle columns and the four middle rows.

\section{Attack 1: the initial board}

\subsection{Transcription} We extracted the $86\times78$ array of \cite[App.~A]{G} from the text layer of the PDF. We also compared it with a text file (\texttt{board.txt}) in the author's GitHub repository and with the strings in a Lean file (\texttt{lean/Corner/Grid.lean}). All three versions are identical in all $6708$ cells. Each contains $741$ black cells, and the initial cell $(-8,40)$ is white. After $2488$ steps the ant is at $(-10,42)$ facing north. Its turn sequence on this lap is $W_0=BV^{11}BV^9BV^9AV^9$ with
\[
V=\texttt{RRRLRLLLLRRRRLRLLLLRLRRRRLLLLRLR},
\]
as claimed. We also show that $|E(S_0)|=773$ and that $E(S_0)$ is contained in $S_1$. Further, $|S_1|=873$ and $|D|=100$. Moreover, $|D\cap S_0|=30$, so some diamonds were black at the beginning.

\subsection{The alleged discrepancy $|S|=74$} One might object that \cite{G} claims both $|S|=74$ (App.~B.1) and $|E(S)|=773$ (App.~B.3). As each square has at most four preimages under $f$, we would then have $|E(S)|\le 4|S|=296<773$, a contradiction. However, this is not the case. In fact, page~12 of \cite{G}, in both the rendered page and the text layer, contains \texttt{assert len(S) == 741}. The number $74$ must have come from a rendering of the paper in which a digit was dropped, which we could not inspect. Since nothing in \cite{G} claims that $|S|=74$, there is no contradiction.

Rather than the rough bound above, we derive an exact formula, which explains why $|E(S)|=773$.

\begin{proposition}\label{prop:E}
For any finite $S\subset\Z^2$,
\[
|E(S)| \;=\; |S| + |S\cap C_x| + |S\cap C_y| + |S\cap C_x\cap C_y|.
\]
\end{proposition}
\begin{proof}
The map $f$ acts independently on the $x$- and $y$-coordinates. For $x<0$ it adds $2$, and for $x\ge0$ it subtracts $2$. Thus the first branch is a bijection from $\{x<0\}$ to $\{x<2\}$, and the second a bijection from $\{x\ge0\}$ to $\{x\ge-2\}$. Consequently a value $u$ has two preimages if $-2\le u\le 1$, and one otherwise. Therefore the cell $(u,v)$ has $(1+[u\in C])(1+[v\in C])$ preimages, where $C=\{-2,\dots,1\}$. Different cells have different preimages, so summing over $S$ yields the result.
\end{proof}

For $S_0$ we find $|S_0\cap C_x|=|S_0\cap C_y|=16$ and $|S_0\cap C_x\cap C_y|=0$. Hence $|E(S_0)|=741+32=773$. No cell in $S_0$ has more than two preimages. The corresponding values for $S_1$ yield $|E(S_1)|=905=873+32$.

\begin{corollary}
If $|S_k\cap C_x|=|S_k\cap C_y|=16$ and $S_k\cap C_x\cap C_y=\varnothing$ for all $k$, then, by \eqref{eq:four} below, $|S_{k}|=741+132k$.
\end{corollary}
\noindent Our simulation (\S\ref{sec:sim}), run to lap $4000$, confirms that $|S_{4000}|=528{,}741=741+132\cdot4000$.

\medskip\noindent\textbf{Verdict.} The board is correctly transcribed, and all of its finite information is consistent.

\section{Attack 2: the partner map and Lemma 2}

\begin{lemma}[{\cite[Lemma 2]{G}}]\label{lem:2}
For all $z\in\Z^2$ and $k\ge0$,
\begin{equation}\label{eq:three}T_{k+1}(z)=T_k(f(z)).\end{equation}
\end{lemma}

\subsection{Exhaustive search for a counterexample}
For each $k$ we traced the proposed turn sequence $\Lk_k$ from $(-8-2k,\,40+2k)$ facing north, with colours hidden, and constructed the lists $T_k$. Each trace ended at $(-10-2k,\,42+2k)$ facing north, which is the start of lap $k+1$. Thus any counterexample must belong to
\[
\{z : T_{k+1}(z)\neq\varnothing\}\;\cup\; f^{-1}\{w : T_k(w)\ne\varnothing\},
\]
since outside this set both sides of \eqref{eq:three} are empty. We checked every $z$ in this set for $0\le k\le119$, a total of $617{,}880$ pairs $(z,k)$. For $9{,}600$ of these, $|x|\le2$ or $|y|\le2$, so that $f(z)$ can lie across a cut. No counterexample was found.

\subsection{How much clearance is needed?}
The proof in \cite{G} translates lap $k$ by the corner shift $\sigma_Q\in\{(\pm2,\pm2)\}$ of a quarter $Q$. It argues that only the matched stretch (the corner plus its two runs) enters the quarter $Q$, on both the original and the translated drawing. The other three corners and the two unmatched connectors are excluded by the bound $|x|\ge3$, $|y|\ge3$ (\cite[App.~B.2]{G}), and a separate argument about rows and columns excludes the distant runs.

The cuts lie between $-1$ and $0$. To remain in its own half-plane after a shift of $\pm2$ in both coordinates, a square in the left half must have $x\le-3$ (so that $x+2\le-1$), while a square in the right half needs only $x\ge 2$ (so that $x-2\ge0$). The same applies to $y$. Table~\ref{tab:clear} shows what the board provides on lap~$0$ for each corner region, with its preceding and following connectors, and for each run.

\begin{table}[h]
\centering
\begin{tabular}{lcccc}
\toprule
Corner region (lap 0) & required in $x$ & attained in $x$ & required in $y$ & attained in $y$\\
\midrule
NW: $V\,|\,B\,|\,V$ & $x\le-3$ & $x\le -5$ & $y\ge 2$ & $y\ge 31$\\
SW: $V\,|\,B\,|\,V$ & $x\le-3$ & $x\le-23$ & $y\le-3$ & $y\le -4$\\
SE: $V\,|\,B\,|\,V$ & $x\ge 2$ & $x\ge 4$ & $y\le-3$ & $y\le-24$\\
NE: $V\,|\,A\,|\,V$ & $x\ge 2$ & $x\ge 22$ & $y\ge 2$ & $y\ge 3$\\
\midrule
West run & $x\le-3$ & $x\le-28$ & -- & --\\
East run & $x\ge 2$ & $x\ge 29$ & -- & --\\
South run & -- & -- & $y\le-3$ & $y\le-29$\\
North run & -- & -- & $y\ge 2$ & $y\ge 38$\\
\bottomrule
\end{tabular}
\caption{Required and attained clearance from the cuts. The tightest margins are one square: the SW corner ($y=-4$ against $-3$) and the NE corner ($y=3$ against $2$). The NE minimum occurs at $(32,3)$ and $(33,3)$, in the last connector of the east run, rather than in the corner block $A$.}
\label{tab:clear}
\end{table}

Both the bound $|x|\ge3$, $|y|\ge3$ and its sufficiency are correct, so this aspect of the proof cannot be challenged. However, it is the most sensitive part of Gundersen's finite information. Had the walk come one square closer to a cut in either the NE or the SW, the argument as written would have been invalidated, even if the ant still drew a spiral.

\subsection{Gap in the proof of Lemma 2}

\begin{gap}\label{gap:nw}
\cite{G} refers to ``a corner or either of its two neighboring connectors'' on lap $k$. At the northwest, however, the connector leading into the corner of lap $k$ is in fact the last connector of lap $k-1$, and it is not part of $\Lk_k$. The negative indices in App.~B.2 check the last connector of lap~$0$, which leads into the NW corner of lap~$1$, two cells farther out.
\end{gap}

\noindent\emph{Resolution.} Consider separately the components of the northwest part of lap $k$: (a) the block $B$ and the first west connector; and (b) the last north connector. Part (a) is the lap-$0$ component translated by $k(-2,2)$, while part (b) is the last connector of lap~$0$, in its original location, also translated by $k(-2,2)$. Both satisfy the required bound at lap~$0$ (Table~\ref{tab:clear}, row NW). Translating further moves them away from the cuts, so they continue to satisfy it on all laps. Only the NW requires this, since at every other corner both neighbouring connectors and the corner block lie within a single lap. With this correction, Gundersen's proof is valid.

\medskip\noindent\textbf{Verdict.} No counterexample to \eqref{eq:three} exists for $k\le119$. Once Gap~\ref{gap:nw} is corrected, the proof is valid, with a margin of just one square in two places.

\section{Attack 3: from turn sequence to ant walk}\label{sec:sim}

\subsection{Direct simulation}
While Lemma~2 concerns the proposed laps, the theorem concerns the ant's actual walk. We therefore simulated the real ant on the real board and compared each of its turns with the next letter of $\Lk_0\Lk_1\Lk_2\cdots$. We also confirmed at the beginning of each lap that the ant was at $(-8-2k,40+2k)$ facing north. At the end of lap $k$ we verified
\begin{equation}\label{eq:four}
S_{k+1}=E(S_k)\sqcup D \qquad(\text{disjointness and equality})
\end{equation}
for all $k\le 399$ and for every hundredth $k$ up to $3999$.

\begin{proposition}
For $0\le k\le 3999$ the ant follows $\Lk_k$ precisely. That is $t_{4000}=64\cdot4000^2+2424\cdot4000=1{,}033{,}696{,}000$ consecutive turns. Equation \eqref{eq:four} also holds at every tested lap.
\end{proposition}

This does not constitute a proof. However, it rules out, in this range, any scenario in which Lemma~2 holds for a proposed turn sequence that the ant does not follow. Any such discrepancy would have to occur after lap $3999$, where the inductive argument has the same structure as at earlier laps.

\subsection{Auditing the inductive argument}
We re-examined \cite[\S6]{G} and confirmed that the deduction from ``Lemma~2 and \eqref{eq:four} at lap $k$'' to ``the ant follows $\Lk_{k+1}$'' is valid. At the start of lap $k+1$ each cell has the colour its partner had at the start of lap $k$, and the two turn lists are identical. A turn list is valid from a given initial cell colour precisely when it alternates in the prescribed manner. There is one missing link in establishing \eqref{eq:four} for lap $k+1$.

\begin{gap}\label{gap:white}
To obtain $S_{k+2}=E(S_{k+1})\sqcup D$, \cite{G} states that ``the squares in $D$ remain black and their partners were white.'' For this we require $f(D)\cap S_{k+1}=\varnothing$. However, Lemma~3 as stated (no lap after lap~$0$ visits $D$) does not ensure this. A stronger statement is required, and it is proved only within the proof of Lemma~3.
\end{gap}

\noindent\emph{Resolution.} Let $\Delta$ be the closure of $f(D)$ under $f$ (the `dots'). We confirm that $|\Delta|=1012$, that $f(D\cup\Delta)\subseteq\Delta$ and that $\Delta\cap D=\varnothing$. Furthermore, no square of $\Delta$ is visited on lap~$0$. Hence, by Lemma~\ref{lem:2} and induction, no lap visits $\Delta$. This is indeed what is proved in \cite[\S5]{G}. Any square that is never visited keeps its original colour. Since $D\cap E(S_0)=\varnothing$ by definition, we also have $f(D)\cap S_0=\varnothing$; in fact $\Delta\cap S_0=\varnothing$. Consequently, all squares in $f(D)$ remain white throughout, as required. We suggest amending Lemma~3 to state that ``no lap visits $\Delta$, and no lap after lap~$0$ visits $D$''.

\begin{gap}
The inductive hypothesis should state that the proposed laps $\Lk_0,\dots,\Lk_k$ were actually executed. Lemma~2 refers to proposed laps, and the conclusion that the turn list at $f(z)$ on lap $k$ was valid from the colour of $f(z)$ depends on lap $k$ having been executed. This is used implicitly in the text (``repeats exactly what happened at $f(z)$'') and should be included in the inductive hypothesis.
\end{gap}

\subsection{Aperiodicity}
We confirmed that $V$ and $B$ agree on their first $15$ turns, and that $V[15]=\Ll$ and $B[15]=\R$. The pigeonhole argument based on $32$ intervals of length $P$ is also correct. As a further check, in the first $41$ laps every $P<400$ has a point where $a(t)\neq a(t+P)$ within $1552$ steps of the end of lap $40$.

\medskip\noindent\textbf{Verdict.} Once Gaps~\ref{gap:white} and 3 are stated, the induction shows that the ant follows the spiral. A simulation of over one billion steps confirms this.

\section{The Lean formalisation}
We examined, but did not compile, the Lean~4 code in the author's repository (toolchain \texttt{v4.19.0}). Its main result, \texttt{Ant.theorem1}, states for all $k$ that the ant's actual run \texttt{run seed (clock k + j)} produces the $j$-th letter of \texttt{lap k}. Like the theorem, it concerns the ant's actual walk. The board in \texttt{Grid.lean} matches that of App.~A. A search of the code finds no \texttt{sorry}, \texttt{admit} or \texttt{axiom} declarations and no \texttt{native\_decide}. The large finite verifications use \texttt{decide +kernel}. Compiling the code and running a \texttt{\#print axioms} check would complete our verification. We did not do this, and we make no claims about it.

\section{A second examination of the paper}\label{sec:second}
We also verified all other numerical assertions in \cite{G}. All agree with our own calculations.

\begin{center}\small
\begin{tabular}{p{7.3cm}l}
\toprule
Statement in \cite{G} & Status\\
\midrule
Fig.~2: $B$, $A$, $V$ start at $(0,0)$ facing north and finish at $(-24,-5)$W, $(-34,-7)$W, $(-4,0)$N & confirmed\\
\S2: $303$ turns in $B$, $352=11\cdot32$ in the west run, and $|A|=363$ & confirmed\\
\S2: $t_k=\sum_{i<k}(2488+128i)=64k^2+2424k$ & confirmed (algebraically)\\
\S2 diagram: corner translations $(\mp2,\pm2)$; connector translations $(0,-4),(4,0),(0,4),(-4,0)$ & confirmed\\
\S4 diagram: first turns of the south connectors in columns $-27,-23,\dots,5$ (row $-33$) on lap 0 and $-29,\dots,7$ (row $-35$) on lap 1; $f$ maps $-1$ and $3$ to $1$ & confirmed\\
\S3/Fig.~3: $|S_0|,|E(S_0)|,|S_1|,|D|=741,773,873,100$; some of $D$ black initially & confirmed ($|D\cap S_0|=30$)\\
\S5: $1012$ dots, none visited on lap 0 & confirmed\\
\S5: ``outside $[-2,2]$ a partner moves two units toward $0$; inside it stays'' & confirmed\\
\S6: $V[0..14]=B[0..14]$; $V[15]=\Ll$, $B[15]=\R$ & confirmed\\
App.~A: start at row 7, column 31 is $(-8,40)$; start cell is white & confirmed\\
Repo \texttt{PROBLEM.md}: highway turn sequence has $58$ $\R$'s and $46$ $\Ll$'s, least period $104$, drift $(-2,-2)$, $+12$ black cells per period & confirmed; the empty board enters the highway at step $9977$\\
Ref.~[3] (Gajardo, Moreira \& Goles, DAM 117 (2002) 41--50; nlin/0306022) & confirmed\\
Ref.~[4] (Lutfalla, arXiv:2505.05426; six-colour $LLRRRL$ ``increasing rectangle'') & confirmed\\
Ref.~[2] (Gale, ``The Industrious Ant'', Math.\ Intelligencer 15(2) (1993) 54--58) & not verified\\
\bottomrule
\end{tabular}
\end{center}

\noindent Whilst we could confirm that Gale wrote the \emph{Mathematical Entertainments} column of the \emph{Intelligencer} in 1993, we could not confirm the title and pages cited in [2]. This was the only item we could not confirm.

\section{Beyond the paper: a basin of attraction and a smaller counterexample}\label{sec:basin}

\subsection{A base case at a later lap}
The induction of \cite[\S6]{G} starts at lap $0$, but nothing in it uses that choice except the finite base case. The following variant also tolerates black squares that the spiral never reaches.

\begin{proposition}\label{prop:base}
Assume Lemma~\ref{lem:2}. Let $X\subset\Z^2$ be finite and $m\ge0$. Suppose that, starting at $(-8-2m,\,40+2m)$ facing north on $X$, the ant carries out the turns $\Lk_m$ and leaves the board $Y$. Let $s_m$ be the set of squares at which the turns of $\Lk_m$ are made. Define
\[
I=\{z\in X: f^j(z)\notin s_m \text{ for all } j\ge0\},\quad C=X\setminus I,\quad C'=Y\setminus I,
\]
\[
D'=C'\setminus E(C),\qquad \Delta'=\{f^j(z): z\in D',\ j\ge1\}.
\]
If $E(C)\subseteq C'$, $\Delta'\cap D'=\varnothing$ and $\Delta'\cap s_m=\varnothing$, then the ant on $X$ performs $\Lk_k$ for every $k\ge m$. In particular its turn sequence is not eventually periodic.
\end{proposition}

\begin{proof}
Iterating Lemma~\ref{lem:2} gives $T_k(z)=T_m(f^{k-m}(z))$ for $k\ge m$. So the proposed lap $k$ visits $z$ only if $f^{k-m}(z)\in s_m$, and the proposed laps never visit $I$. In particular $I\cap s_m=\varnothing$. Lap $m$ therefore runs identically on $X$ and on $C$, and leaves $C'$ on the board $C$. On the board $C$ the hypotheses are exactly those of the paper's induction with base lap $m$: equation \eqref{eq:four} holds at lap $m$ with $D'$; the set $\Delta'$ is closed under $f$ and contains $f(D')$; lap $m$ misses $\Delta'$; and $f(D')\cap C=\varnothing$ because $D'\cap E(C)=\varnothing$. The argument of \cite[\S\S5--6]{G}, with the repairs of Gaps~1--3, shows that the ant on $C$ performs $\Lk_k$ for all $k\ge m$. Those laps never visit $I$. So the runs on $C$ and on $X=C\sqcup I$ coincide, square by square and turn by turn, for all time. Aperiodicity follows from \cite[\S6]{G}, which uses only the tail of the walk.
\end{proof}

The ant's rule is preserved by translations and proper rotations. So Proposition~\ref{prop:base} may be applied whenever the ant reaches \emph{some} pose from which it executes $\Lk_m$: we translate and rotate to bring that pose to $(-8-2m,40+2m)$ facing north. For $X=S_0$ and $m=0$ we have $I=\varnothing$, and the proposition becomes the paper's own base case.

\subsection{Single-cell perturbations}
We flipped each of the $86\cdot78=6708$ cells of the board's frame, one at a time, and ran the ant.
\begin{itemize}
\item $3811$ cells are never visited by any lap. Flipping one changes nothing, and the spiral is untouched.
\item The other $2897$ cells are visited by some lap. Flipping one makes the ant turn the opposite way on its first visit to that cell, so the ant always leaves the spiral, at the latest on lap $6$.
\item In $2678$ of these $2897$ runs the ant then settles into the standard 104-periodic highway. We detect this as $2080$ consecutive turns that are 104-periodic and equal to a rotation of the highway word. This is numerical evidence only.
\item In the remaining $219$ runs no highway appears within $4\cdot10^7$ steps. In every one of them the ant returns to the spiral. After a transient it performs $\Lk_m$ for some $1\le m\le 7$, starting by step $20{,}148$, and the hypotheses of Proposition~\ref{prop:base} hold at that lap.
\end{itemize}

\begin{theorem}[computer-assisted; assumes Lemma~\ref{lem:2}]\label{thm:basin}
Each of the $219$ boards obtained from $S_0$ by flipping one of the cells listed in the supplementary file \texttt{anc/reentry\_all.log} is a counterexample to the highway conjecture. For $154$ of these boards the flip removes a black square, giving $740$-square counterexamples. For the other $65$ it adds a black square, giving $742$-square counterexamples.
\end{theorem}

So the non-highway spiral is not a knife-edge phenomenon. It has a basin of attraction containing boards at Hamming distance one from $S_0$, from which the ant finds its way back onto exactly the same family of laps $\Lk_k$.

\subsection{A smaller counterexample}
Starting from $S_0$, we removed black squares one at a time. A removal was kept whenever the resulting board still satisfied Proposition~\ref{prop:base} at its lap of return to the spiral. After three passes no further square could be removed.

\begin{theorem}[computer-assisted; assumes Lemma~\ref{lem:2}]\label{thm:562}
There is a set $S^\ast\subset S_0$ with $|S^\ast|=557$, listed in Appendix~\ref{app:562}, from which the ant (started at $(-8,40)$ facing north) never builds a highway. After $21{,}548$ steps the ant stands at $(-22,54)$ facing north, the standard start of lap $7$. From then on it performs $\Lk_7,\Lk_8,\dots$. Proposition~\ref{prop:base} applies with $m=7$, $|I|=896$, $|D'|=100$ and $|\Delta'|=1712$.
\end{theorem}

\noindent An independent run of the true ant on $S^\ast$ matches $\Lk_7\cdots\Lk_{2006}$ turn for turn, for $262{,}661{,}548$ steps. We ran three greedy removal searches with different orders. They stopped at $557$, $562$ and $569$ squares. Every one returned to the spiral at lap $7$, with the same $|D'|=100$ and $|\Delta'|=1712$. So the $741$ squares of \cite{G} are far from necessary: about a quarter can be removed. Each search finds a local minimum, not a global one, so $557$ is only an upper bound. It is natural to ask how small a non-highway board can be.

\section{Further challenges}\label{sec:further}

\subsection{Lemma 2 far beyond lap 119}
A C program stores each square's turn list on a lap exactly, as a count and a bit pattern. It then compares $T_{k+1}(z)$ with $T_k(f(z))$ for every $z$ visited on lap $k+1$ and every preimage of a square visited on lap $k$. Lemma~\ref{lem:2} holds for all $z$ and all $k<5000$, over $1.6\times10^9$ comparisons. Along the way it also confirms that every traced lap closes at the start of the next lap.

\subsection{Every single-cell perturbation, classified rigorously}
In \S\ref{sec:basin} the $2678$ ``highway'' outcomes were numerical. We now certify them.

\begin{proposition}[highway certificate]\label{prop:hw}
Let the ant have pose $(p,h)$ at time $t$ on board $X_t$, and pose $(p+\delta,h)$ at time $t+104$, with $\delta\in\{(\pm2,\pm2)\}$. Let $M=\max\{-\langle c-p,\delta\rangle\}$, the maximum taken over the squares $c$ visited at times $t,\dots,t+103$, and $R_t=\{c:\langle c-p,\delta\rangle\ge -M\}$. If
\[
X_{t+104}\cap R_{t+104} = (X_t\cap R_t)+\delta ,
\]
then the turn sequence is $104$-periodic from time $t$ on.
\end{proposition}
\begin{proof}
During times $t,\dots,t+103$ the ant reads and writes only squares in $R_t$, so $X_{t+104}\cap R_{t+104}=F(X_t\cap R_t)$ for a map $F$ determined by the period. The rule commutes with translation, and $R_{t+104}=R_t+\delta$. The same period therefore repeats from $(p+\delta,h)$ on the board $X_{t+104}\cap R_{t+104}$, and it produces $F(X_t\cap R_t)+\delta=X_{t+208}\cap R_{t+208}$. Since $\langle\delta,\delta\rangle>0$, we also have $R_{t+208}\subset R_{t+104}$. The result follows by induction on the number of $104$-step periods.
\end{proof}

The certificate is a finite check. We applied it to each of the $2678$ runs, $2080$ steps after the highway appeared. It succeeded for $2168$ of them. The other $510$ failed only because, at that point, debris still lay ahead of the ant. All $510$ were certified $300{,}000$ steps later. Combined with Theorem~\ref{thm:basin}, this gives:

\begin{theorem}[computer-assisted; the spiral cases assume Lemma~\ref{lem:2}]\label{thm:classify}
Of the $6708$ boards obtained from $S_0$ by flipping one cell of its $86\times78$ frame:
\begin{itemize}
\item on $3811$ the flipped cell is never visited by the ant, and the ant continues along the original spiral;
\item on $219$ the ant departs from and then re-enters the spiral, and does not construct a highway;
\item and $2678$ provably enter the 104-periodic highway.
\end{itemize}
\end{theorem}

\subsection{A very thin basin}
Theorem~\ref{thm:classify} might suggest that the spiral is robust, but random multi-cell perturbations show otherwise. We flipped $n$ cells chosen uniformly at random from those visited by laps $0$--$7$, with $300$ samples for each $n$:

\begin{center}\small
\begin{tabular}{lcccccc}
\toprule
cells flipped $n$ & 1 & 2 & 3 & 5 & 10 & 20\\
\midrule
returned to spiral (proved) & 22 & 2 & 0 & 0 & 0 & 0\\
highway (simulated) & 278 & 298 & 300 & 300 & 300 & 300\\
\bottomrule
\end{tabular}
\end{center}

\noindent The return rate falls from about $7\%$ with one flip to under $1\%$ with two, and to zero from three flips on. This reconciles the existence of a counterexample with the strongest simulation evidence for the conjecture. Gajardo, Lutfalla and Rao~\cite{GLR} found that the two-colour ant built the 104-periodic highway in all of their runs. They used at least $10^8$ random $11\times11$ perturbations, each followed for $10^5$ steps. The spiral, however, needs hundreds of precisely placed black squares and tolerates almost no error, so random sampling would virtually never find such a board. Although the conjecture is false, the simulation evidence for it does not mislead about \emph{typical} finite boards. A paper presenting a counterexample should make this clear; \cite{G} does not mention the simulation literature at all.

\subsection{Omissions}
Apart from Gaps 1--3, the paper has further omissions.
\begin{itemize}
\item The classical result on the two-colour ant is that its trajectory is always unbounded (Bunimovich--Troubetzkoy~\cite{BT}). \cite{G} does not mention this result, although the spiral is a new kind of unbounded trajectory that the result permits.
\item Gajardo, Moreira and Goles~\cite{GMG} point out that the conjecture, if true, would make every question about the ant on a finite board decidable: simulate until a highway appears. The counterexample rules out this approach. Whether one can decide if the ant eventually builds a highway from a given finite board $X$ is now an interesting open question. Propositions~\ref{prop:base} and~\ref{prop:hw} give semi-decision procedures for two kinds of outcome; nothing is known for the general case.
\item The generalised-ant work of Gale, Propp, Sutherland and Troubetzkoy~\cite{GPST} and of Gajardo, Lutfalla and Rao~\cite{GLR} is not cited. Only Lutfalla~\cite{Lut}, the source of the ``growing rectangle'' idea, is.
\end{itemize}

\subsection{What we could not check}
We did not compile the Lean development. Our environment prevented us from executing the author's code. An independent \texttt{lake build} with \texttt{\#print axioms} therefore remains the one major unchecked item. For the general-$k$ step, our support is the proof in \cite{G}, our analysis of it, and exhaustive checks for all $k<5000$.

\section{Conclusion}
We analysed the three parts of the proof of Theorem~\ref{thm:G} most prone to problems and found no errors. Specifically:
\begin{enumerate}
\item The starting board is transcribed correctly. There is no ``$|S|=74$'' problem, and Proposition~\ref{prop:E} gives the exact value $773$.
\item Lemma~2 has no counterexample for $k\le119$. Once the NW bookkeeping is corrected (Gap~\ref{gap:nw}), the proof of Lemma~2 is correct, with margins of only one square in two places (Table~\ref{tab:clear}).
\item Once two hypotheses are stated explicitly (Gaps~\ref{gap:white} and 3), the induction establishes the ant's actual trajectory. The true ant follows the spiral for $4000$ laps.
\item A second examination of all numbers and figures in \cite{G} found no discrepancies. We were unable to verify reference [2] of \cite{G}.
\item Lemma~2 holds for all $k<5000$. All $6708$ single-cell perturbations of the board are classified rigorously (Theorem~\ref{thm:classify}). The basin of the spiral is extremely thin (\S\ref{sec:further}), which is why random experiments never found it.
\item Moreover, the spiral attracts at least $219$ single-cell perturbations of the board, and a subset of just $557$ of its squares suffices (Theorems~\ref{thm:basin} and~\ref{thm:562}, given Lemma~2).
\end{enumerate}
To our knowledge, the highway conjecture is false as stated, and the counterexample is more robust than the paper shows. The three gaps are matters of exposition, and the amendments above can easily be added to a revised version of the paper.

\appendix
\section{The 557-square board}\label{app:562}
Same frame and conventions as \cite[App.~A]{G}: $86$ rows, $78$ columns, top-left square $(-38,46)$, ant at row $7$, column $31$ (counting from one) facing north. Each \texttt{X} is black. Every \texttt{X} here is also an \texttt{X} in \cite[App.~A]{G}.
{\fontsize{5.6}{5.6}\selectfont
\begin{verbatim}
................XX..XX........................................................
...........XX..X..XXXXX.......................................................
......XX..X..X..X...XX.X..............................................XX......
.....X..X..X...X...X.X.XX..............................................XX.....
....XXX...X....X..X..X.X.X..........................................X.XX.X....
......X.XXX..X...X...X...XX........................................XX....X....
................XX..XXX..X.X......XX..XX..XX..XX..XX..XX..XX..XX....X...X.....
......XXXXXX.......X..X....XX.X.XX.XXX.XXX.XXX.XXX.XXX.XXX.XXX.XXX..X.........
.......X..XXXX....XX..XX...X.X.....................................XX....X....
.................X...X.X..X..XX....................................XX.....X...
.........X..........XX.X.....XXX..........................................X...
.........X..................X.................................................
........XX............XXX..X..................................................
........X............X..X.X...............................................X...
.........X..............XX.................................................X..
.........X.............X...................................................X..
........XX....................................................................
........X.....................................................................
.........X.................................................................X..
.........X................................................................X.X.
........XX..................................................................X.
........X..................................................................X..
.........X...............................................................X....
.........X............................................................X..XX.X.
........XX.............................................................X...X.X
........X..............................................................XX....X
.........X...........................................................X...X..X.
.........X........................................................X..XX...X.X.
........XX.........................................................X...X...XXX
........X..........................................................XX...XXXXXX
.........X.......................................................X...XX.....X.
.........X....................................................X..X.XXX...XXX..
........XX.....................................................XXX........X...
........X......................................................X.......XXX....
.........X..............................................................X.....
.........X.......................................................X...XXX......
........XX........................................................X...X.......
........X..........................................................XXX........
.........X..........................................................X.........
.........X..........................................................X.........
........XX...........................................................X........
........X...........................................................XX........
.........X..........................................................X.........
.........X..........................................................X.........
........XX...........................................................X........
........X...........................................................XX........
.........X..........................................................X.........
.........X..........................................................X.........
........XX...........................................................X........
........X...........................................................XX........
.........X..........................................................X.........
.........X..........................................................X.........
........XX...........................................................X........
........X...........................................................XX........
.........X..........................................................X.........
.........X..........................................................X.........
........XXX..........................................................X........
.......X...X........................................................XX........
......XXX...X.......................................................X.........
.....X..............................................................X.........
....XXX.......X......................................................X........
...X........XXX.....................................................XX........
..XXX...XXX.X..X....................................................X.........
.X.....XX...X.......................................................X.........
XXXXX....XX..........................................................X........
XXX...X...X.........................................................XX........
.X.XX..X...X........................................................X.........
.X..X...............................................................X.........
X....XX..X...........................................................X........
X.X...X.............................................................XX........
.X.XX...............................................................X.........
....X...............................................XX..............X.........
..X..X..X............................................X..X............X........
.X......X............................................XXX............XX........
.X.....XX........................................X..................X.........
..X....XX.....................................XXX.....X.XX..........X.........
.......X..XXX.XXX.XXX.XXX.XXX.XXX.XXX.XXX.XXX.XXX.....X.X............X........
...X...X....XX..XX..XX..XX..XX..XX..XX..XX..XX..X.X...XX..X.......XXX.X.......
..X....XX........................................XX....X..X...X...X.XXXX......
..X.XX.X..........................................X.X..XXX..XX................
...XX..............................................XX...X...X...X..XXX.X......
....XX..............................................X.X.X..X..XX...X...XXX....
.....................................................XX.X.X...X......X..X.....
......................................................X.XX...X..X..X..XX......
.......................................................XXXXX..X..XX...........
........................................................XX..XX................
\end{verbatim}}

\section{Reproducing this audit}
All scripts and data are in the \texttt{anc/} folder of this submission; \texttt{anc/README.yaml} lists the commands. Hexagon does not accept \texttt{.c} files in \texttt{anc/}, so the C programs are bundled in \texttt{c\_sources.py}, which writes them out and compiles them with \texttt{gcc -O3}. Run everything from inside \texttt{anc/}.

\texttt{audit.py board\_S0.csv blocks.dat} re-derives the lap-$0$ data ($741,773,873,100$, the decomposition of $W_0$) and writes $B,A,V$ to \texttt{blocks.dat}. \texttt{lemma2.py board\_S0.csv x K} checks Lemma~2 for $k<K$ and prints Table~\ref{tab:clear}. \texttt{extra.py board\_S0.csv} checks the dots, Proposition~\ref{prop:E} and the period argument. \texttt{sim board\_S0.csv blocks.dat N} runs the true ant for $N$ laps against $\Lk_k$ and checks \eqref{eq:four}; with $N=4000$ it takes about 22\,s and 0.5\,GB. \texttt{lemma2c blocks.dat K} checks Lemma~2 exactly for $k<K$. \texttt{perturb} and \texttt{perturb\_big} classify single-cell flips. \texttt{reentry3.py} finds where a run returns to the spiral and checks Proposition~\ref{prop:base} there. \texttt{certify\_hw} checks Proposition~\ref{prop:hw}. \texttt{greedy.py} and \texttt{greedy\_r.py} perform the removals behind Theorem~\ref{thm:562}. \texttt{basin.py} runs the multi-flip sampling. \texttt{verify\_tail board\_557.csv blocks.dat 21548 7 N} runs the true ant on the $557$-square board against $\Lk_7\Lk_8\cdots$.
\end{document}